\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{173E55}
\definecolor{accent}{HTML}{126A65}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\op}{o_{\mathrm p}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\wt}{\operatorname{wt}}
\title{The Longest Path and Cycle in the\\
Barely Supercritical Random Graph}
\author{Varun Sivashankar\thanks{Submitting contributor. The proof was originally found with GPT-5.6 and subsequently simplified by GPT-6.3.}\\
\small Princeton University\\
\small\href{mailto:varunsiva@princeton.edu}{\texttt{varunsiva@princeton.edu}}}
\date{}
\hypersetup{pdftitle={The Longest Path and Cycle in the Barely Supercritical Random Graph},
pdfauthor={Varun Sivashankar}}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
We determine the sharp leading constant for the longest path and cycle
in a barely supercritical Erd\H{o}s--R\'enyi random graph. If
$\varepsilon\to0$ and $\varepsilon^3n\to\infty$, both lengths in
$G(n,(1+\varepsilon)/n)$ are
$(\frac34+\frac{\pi}{2\sqrt3}+o(1))\varepsilon^2n$ edges with high probability.
\end{abstract}

\section{Introduction}
\label{sec:introduction}

The random graph $G(n,p)$ has vertex set $\{1,\ldots,n\}$, with each pair
joined independently with probability $p$. Its component sizes undergo
a phase transition at $p=1/n$. For a fixed $c>1$, Erd\H{o}s and
R\'enyi~\cite{ER} showed that $G(n,c/n)$ has a unique giant component
with $(\rho(c)+o(1))n$ vertices with high probability, where $\rho(c)$
is the positive solution of $1-\rho=e^{-c\rho}$.
Here and throughout, an event holds with high probability if its
probability tends to one as $n\to\infty$.

We study the barely supercritical regime
\[
 G_n\sim G\left(n,\frac{1+\varepsilon}{n}\right),\qquad
 \varepsilon=\varepsilon(n)\longrightarrow0,\qquad
 \varepsilon^3n\longrightarrow\infty.
\]
In this regime the largest component has $(2+o(1))\varepsilon n$ vertices
with high probability~\cite{Luczak-component}. Thus its leading constant
is known exactly. The longest path and cycle are much shorter, of order
$\varepsilon^2n$. We determine their common leading constant.

The difference in scales comes from the structure of the giant component.
Most of its vertices lie in trees attached to a much smaller subgraph~\cite{DKLP}.
A cycle cannot enter a tree attached at a single root, since it would
have to return through that root. A simple path can use such trees only
at its ends. The size of the whole component therefore does not measure
how long a path or cycle can be.

For a finite graph $H$, write $L_{\rm path}(H)$ and $L_{\rm cyc}(H)$ for
the maximum numbers of edges in a simple path and a simple cycle,
respectively, taking the maximum to be zero if none exists.
The notation $Y_n\xrightarrow{\mathrm p}b$ means that
$\Pp(|Y_n-b|>\delta)\to0$ for every fixed $\delta>0$.
We prove the following theorem in Section~\ref{sec:transfer}.

\begin{theorem}\label{thm:main}
If $\varepsilon\to0$ and $\varepsilon^3n\to\infty$, then
\[
 \frac{L_{\rm path}(G_n)}{\varepsilon^2n}
 \xrightarrow{\mathrm p}\frac34+\frac{\pi}{2\sqrt3},
 \qquad
 \frac{L_{\rm cyc}(G_n)}{\varepsilon^2n}
 \xrightarrow{\mathrm p}\frac34+\frac{\pi}{2\sqrt3}.
\]
\end{theorem}

The theorem identifies the sharp constant as
$\frac34+\frac{\pi}{2\sqrt3}=1.656899\ldots$ throughout the regime above.

\subsection{Previous work}

The existence of a giant component does not by itself imply a long
path or cycle. Answering a conjecture of Erd\H{o}s,
Ajtai, Koml\'os and Szemer\'edi~\cite{AKS} proved that for every fixed
$c>1$, $G(n,c/n)$ contains a path of length at least $b(c)n$ with high
probability, for some $b(c)>0$. Their work also gives cycles of linear
length. Fern\'andez de la Vega~\cite{Vega} had obtained a linear-length
result under the stronger assumption $c>4\log2$.

For the barely supercritical regime, \L uczak~\cite{Luczak-cycles}
established the scale $\varepsilon^2n$, with cycle bounds
\[
 \left(\frac43-o(1)\right)\varepsilon^2n
 \le L_{\rm cyc}(G_n)
 \le(1.874+o(1))\varepsilon^2n
\]
with high probability. His upper bound is stronger than the elementary
bound $(2+o(1))\varepsilon^2n$ obtained by counting vertices in the
$2$-core, the largest subgraph of minimum degree at least two.
Kemkes and Wormald~\cite{KW} improved the upper constant to $1.7395$.
Their introduction also records \L uczak's upper constant and an
unpublished announcement by Kim and Wormald of the lower constant $1.5$.
Anastos~\cite{Anastos-lower} subsequently proved the lower bound
$1.581\varepsilon^2n$, valid whenever $\varepsilon^3n\to\infty$ and
$\varepsilon$ is at most a sufficiently small positive constant.
Thus the strongest previously established cycle bounds in our regime
have constants $1.581$ and $1.7395$. Every cycle lower bound also gives
a path lower bound, with the loss of one edge.

There is also a line of work on paths found by depth-first search.
Krivelevich and Sudakov~\cite{KS} gave a short proof that this search
finds a path of length proportional to $\varepsilon^2n$ for sufficiently
small fixed $\varepsilon>0$; their argument extends to
$\varepsilon\to0$ with $\varepsilon^3n/\log n\to\infty$.
Enriquez, Faraud and M\'enard~\cite{EFM} determined the limiting shape
of the search tree for fixed $c>1$. In particular, for $c=1+\varepsilon$
its maximum stack height is $(1+o_{\varepsilon}(1))\varepsilon^2n$,
where $n\to\infty$ first and then $\varepsilon\to0$.
Diskin and Krivelevich~\cite{DK} gave an elementary analysis obtaining
$\varepsilon^2n+O(\varepsilon^3n)$ for the longest path in the search
forest, for sufficiently small fixed $\varepsilon$.
These estimates describe paths found by that search, rather than the
longest path in the entire graph.

For large fixed $c$, work of Bollob\'as~\cite{Bollobas-paths},
Bollob\'as, Fenner and Frieze~\cite{BFF}, and Frieze~\cite{Frieze-cycles}
gave successively stronger bounds on long paths and cycles, covering a
proportion of vertices that approaches one as $c$ grows.
For sufficiently large fixed $c$, Anastos and Frieze~\cite{AF} established
a limiting value for the longest cycle length divided by $n$;
Anastos~\cite{Anastos-note} extended the range of $c$.
Anastos, Erde, Kang and Pfenninger~\cite{AEKP} proved a central limit
theorem for the cycle length in this regime.
Our theorem instead determines the leading constant as the average
degree approaches one.

\subsection{Organization and notation}

The $2$-core of the giant component consists of long chains of degree-two
vertices joining a much smaller set of vertices of degree at least three.
We call these vertices \emph{junctions}. Replacing each chain by a single
edge gives the \emph{kernel}. We give each such edge the length of its
chain as weight. A cycle in the kernel then has weight equal to the
length of the corresponding cycle in the core.

Almost every junction has degree three. At such a junction a cycle uses
either zero or two incident edges, so we must delete one or three.
We first ask how little weight we can delete subject to these local
conditions. Two difficulties remain. The endpoints of a shared edge
must agree on whether to delete it, and the edges we keep must form a
single cycle.

Section~\ref{sec:kernel} states the weighted problem and computes the
cost suggested by the corresponding problem on a cubic tree.
In Section~\ref{sec:agree} we show that two consecutive rounds of the tree
recursion give nearly the same answers. The key observation is that
changing one incoming cost either preserves all three decisions or
changes exactly two of them. Section~\ref{sec:packing} uses this agreement
twice, first to find disjoint paths of large total weight and then to
give a matching upper bound for every path and cycle.

In Section~\ref{sec:join} we generate the random pairing in an order that
leaves a supply of random chords until after we have chosen the paths.
A weighted depth-first search then finds a single cycle that retains
almost all the weight of the paths. Section~\ref{sec:transfer} applies the description
of the giant component due to Ding, Kim, Lubetzky and Peres~\cite{DKLP}
to deduce Theorem~\ref{thm:main}.

All limits are as $n\to\infty$, or as the number $N$ of cubic vertices
tends to infinity in the weighted problem, unless otherwise specified.
For deterministic $a_n>0$, we write $Y_n=o_{\mathrm p}(a_n)$ when
$Y_n/a_n\xrightarrow{\mathrm p}0$. We write $Y_n=O_{\mathrm p}(a_n)$
if, for every $\eta>0$, some constant $M$ satisfies
$\Pp(|Y_n|>Ma_n)<\eta$ for all sufficiently large $n$.

\section{The weighted kernel}\label{sec:kernel}

We use the configuration model of Bollob\'as~\cite{Bollobas-configuration}.
A \emph{uniform pairing} with given degrees is obtained by putting the prescribed
number of distinguishable half-edges at each vertex and matching all half-edges
uniformly at random. Loops and parallel edges are allowed, and a loop counts
twice towards the degree. We call a vertex of degree three \emph{cubic}.
Write $\wt(F)$ for the total weight of an edge set $F$ and $\Exp(1)$ for
the exponential distribution of mean one.
\begin{theorem}\label{thm:kernel}
Consider a uniform pairing with $N\to\infty$ cubic vertices and total degree
$B=o(N)$ at all other vertices. Give the edges independent $\Exp(1)$ weights.
The heaviest simple path and the heaviest simple cycle both have weight
\[
 (a+\op(1))N,\qquad a=\frac9{16}+\frac{3\pi}{8\sqrt3}.
\]
\end{theorem}

To see where this leads, recall that a kernel edge represents a chain in
the core. In the model of Section~\ref{sec:transfer} there are
$(4/3+\op(1))\varepsilon^3 n$ cubic vertices and the mean chain length
is asymptotic to $1/\varepsilon$. Rescaling the chain lengths by
$\varepsilon$ gives approximately exponential weights. This explains the
factor $4/3$ relating $a$ to the constant in Theorem~\ref{thm:main}.

\subsection{The recursion on a tree}\label{sec:tree}

At each cubic vertex we require an odd number of deletions, as in the
complement of a cycle. Consider a branch of a cubic tree. Its top vertex
has two children and one edge leading to its parent. Let $H$ be the extra cost in the branch if the
parent edge is deleted instead of kept. Exclude the weight of the parent edge
itself. Once we include that weight $W$, the cost reported to the parent is
$Y=W+H$. These costs can be negative since deleting an edge may allow us to
keep an expensive edge farther down.

If the two children report costs $b,c$, then deleting the parent edge
allows zero or two child deletions. Keeping it requires one. Consequently
\begin{equation}\label{eq:M}
 H=M(b,c):=\min(0,b+c)-\min(b,c).
\end{equation}
The magnitude of $M$ is $\min(|b|,|c|)$. Its sign is positive for opposite
signs and negative for equal signs, apart from zero inputs.

At a vertex with three incoming costs $y=(y_1,y_2,y_3)$ let $x(y)$ minimize
$y\cdot x$ over
\[
  \mathcal A=\{100,010,001,111\},
\]
where a one means deletion. The independent continuous inputs we use on the
tree give a unique minimizer almost surely. For $\{i,j,k\}=\{1,2,3\}$ the extra cost of forcing $x_i=1$ instead of
$x_i=0$ is
\begin{equation}\label{eq:choice}
 d_i=y_i+M(y_j,y_k),\qquad x_i(y)=\ind_{\{d_i<0\}}.
\end{equation}

\subsection{A distribution that reproduces itself}
We want independent inputs $Y_1,Y_2$ with the same law as the output
$W+M(Y_1,Y_2)$, where $W$ is an independent mean-one exponential. Write
\[
 u(t)=\Pp(Y>t),\qquad v(t)=\Pp(Y<-t)\qquad(t\ge0).
\]
The sign rule gives $\Pp(H>t)=2uv$ and $\Pp(H<-t)=u^2+v^2$.
Adding an independent exponential has a convenient effect. If $S(x)=\Pp(W+H>x)$,
then conditioning on $H$ gives
\[
 S(x)=\Pp(H>x)+\E[e^{H-x}\ind_{\{H\le x\}}],
 \qquad S'(x)+S(x)=\Pp(H>x).
\]
Indeed the expectation is precisely the density of $W+H$.
Applying the identity at $t$ and $-t$ gives the equations
\begin{equation}\label{eq:tails}
 u'=u(2v-1),\qquad v'=v(1-v)-u^2.
\end{equation}
They are also sufficient. The proposed survival function and $S$ then solve
the same linear equation on the real line. Their difference is a multiple
of $e^{-x}$, which must vanish since both are bounded as $x\to-\infty$.

The two equations fit together neatly. Since $u(1-2v)=-u'$, we have
\[
 [uv(1-v)]'=u'v(1-v)+u(1-2v)v'=u'\bigl(v(1-v)-v'\bigr)=u^2u'.
\]
The tails vanish at infinity, so
$u^2=3v(1-v)$ for the positive solution. Since $u(0)+v(0)=1$, this gives
$v(0)=1/4$, and now $v'=-2v(1-v)$. Thus
\begin{equation}\label{eq:law}
 \boxed{\displaystyle v(t)=\frac1{1+3e^{2t}},\qquad
 u(t)=\frac{3e^t}{1+3e^{2t}}.}
\end{equation}
These decreasing tails define a continuous distribution and satisfy
\eqref{eq:tails}, verifying the desired identity in law. In particular $Y$
and $H$ have finite second moments, and $Y$ has strictly positive density on
every finite interval. We only need this one solution.

\subsection{The cost of an edge}
An edge between two independent branches should be deleted when
$W+H_1+H_2<0$. Here $H_1,H_2$ are independent copies of $H$ and are
independent of $W$. Counting half of each incident edge at a cubic vertex
gives the proposed deleted weight per vertex
\begin{equation}\label{eq:cost}
 c_*:=\tfrac32\E[W\ind_{\{W+H_1+H_2<0\}}]
     =\tfrac32\Pp(Y_1+Y_2<0).
\end{equation}
Indeed $w e^{-w}$ is the density of the sum of two independent mean-one
exponentials. We can therefore give one exponential to each branch.
If the smaller of $Y_1,Y_2$ is $-t$, their sum is negative exactly when the
other lies between $-t$ and $t$. The two possible orders give
\begin{align*}
 c_*&=3\int_0^\infty (1-u-v)(-v')\,dt
     =3\int_0^{1/4}\!\bigl(1-z-\sqrt{3z(1-z)}\bigr)\,dz\\
    &=\frac{15}{16}-\frac{3\pi}{8\sqrt3}.
\end{align*}
For the last equality, $z=\sin^2\theta$ gives
$\int_0^{1/4}\sqrt{z(1-z)}\,dz=\pi/24-\sqrt3/32$.
The remaining weight per vertex is $3/2-c_*=a$.

Figure~\ref{fig:cost-area} gives a geometric interpretation of the integral.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=18cm,y=3.1cm,>=stealth,font=\small]
 \fill[gray!18]
   plot[domain=0:30,samples=90] ({sin(\x)^2},{sqrt(3)*sin(\x)*cos(\x)})
   --(0,1)--cycle;
 \draw[->] (0,0)--(0.29,0) node[right] {$v$};
 \draw[->] (0,0)--(0,1.13) node[above] {$u$};
 \draw[thick] (0,1)--(0.25,0.75);
 \draw[thick,domain=0:30,samples=90]
   plot ({sin(\x)^2},{sqrt(3)*sin(\x)*cos(\x)});
 \draw[densely dashed,gray] (0.25,0)--(0.25,0.75);
 \draw (0.25,0.015)--(0.25,-0.015) node[below] {$1/4$};
 \draw (0.0025,1)--(-0.0025,1) node[left] {$1$};
 \node[below left] at (0,0) {$0$};
 \node at (0.135,1.02) {$u=1-v$};
 \node at (0.177,0.39) {$u=\sqrt{3v(1-v)}$};
 \node at (0.062,0.69) {area $=c_*/3$};
\end{tikzpicture}
\caption{The limiting discarded cost is three times the shaded area.
The two boundary curves meet at $(v,u)=(1/4,3/4)$.}
\label{fig:cost-area}
\end{figure}

\section{Why neighboring decisions agree}\label{sec:agree}

The calculation so far determines the distribution of a single message.
A vertex sees three incoming costs and chooses a minimum-cost pattern. On a
shared edge the two endpoints see different triples. We will show that they
almost always agree by comparing two consecutive rounds of the recursion.
For this purpose it suffices to control the difference between successive
messages.

On the cubic tree initialize each directed edge with an independent copy
$H^0$ of $H$, independent of the edge weights. In each round use
\[
 Y^r_{v\to u}=W_{uv}+H^r_{v\to u},\qquad
 H^{r+1}_{v\to u}=M(Y^r_{w\to v},Y^r_{z\to v}),
\]
where $w,z$ are the two other neighbors of $v$. A message uses only the
branch behind it. At every round the incoming costs at a vertex are
independent copies of $Y$, by \eqref{eq:law}. We use a single assignment
of weights and initial messages for the entire calculation.

\begin{lemma}\label{lem:stability}
On a fixed directed edge, $\E|H^{r+1}-H^r|\to0$.
\end{lemma}
\begin{proof}
Write $(A,A')$ for a pair of consecutive costs $(Y^r,Y^{r+1})$.
For independent fresh costs $B,C$ with law $Y$ let
\[
 p_r=\Pp\bigl(x_1(A,B,C)\ne x_1(A',B,C)\bigr).
\]
Changing only the first cost can change the minimizing pattern only if
the first bit changes, since within each class of patterns with fixed
first bit the relative costs stay the same. Any two distinct patterns
in $\mathcal A$ differ in exactly two bits. Hence whenever the first bit
changes, precisely one of the two others changes. By symmetry the chance
that the third bit changes is $p_r/2$.

Now take $(B,B')$ to be an independent copy of $(A,A')$, and take $C$
independently with law $Y$. Follow the third bit through
\begin{equation}\label{eq:changes}
 (A,B,C)\quad\longrightarrow\quad(A',B,C)
       \quad\longrightarrow\quad(A',B',C).
\end{equation}
Each step flips it with probability $p_r/2$, since $A'$ also has law $Y$. The chance that the initial
and final bits differ is exactly $p_{r+1}$. Indeed, by \eqref{eq:choice}
we are comparing the signs of $C+M(A,B)$ and $C+M(A',B')$. Write
$C=W+M(D,E)$ for fresh independent $W,D,E$ of laws $\Exp(1),Y,Y$.
Then $W+M(A,B)$ and $W+M(A',B')$ form the next pair of consecutive costs,
tested against $M(D,E)$ as in the definition of $p_{r+1}$. Thus
\begin{equation}\label{eq:twice}
 p_r-p_{r+1}=2\Pp(\text{the third bit flips twice in \eqref{eq:changes}}).
\end{equation}
Thus $p_r$ is nonincreasing and bounded below by zero. It follows from
\eqref{eq:twice} that the probability of two flips tends to zero.

To see what this tells us about the costs, put
$q_r(t)=\Pp(A\le t<A')=\Pp(A'\le t<A)$, using equality of the two
marginal laws. Condition on $C=t>0$. The third bit is one precisely when
the first two costs are both above $t$ or both below $-t$.
If $A\le t<A'$ and $B'\le t<B$, the three successive bits are $0,1,0$.
The same happens if $A'\le -t<A$ and $B\le-t<B'$. In both cases the two costs lie on the same extreme side only at the
middle step. These events are disjoint. Independence of the two pairs therefore gives
\[
 \int_0^\infty\!\bigl(q_r(t)^2+q_r(-t)^2\bigr)(-u'(t))\,dt
 \le \tfrac12(p_r-p_{r+1})\longrightarrow0.
\]
On each fixed $[0,T]$ the density $-u'$ is bounded away from zero, so
Cauchy--Schwarz gives $\int_{-T}^T q_r(t)\,dt\to0$. Outside this interval
$q_r(t)$ is bounded by the corresponding tail of $Y$, which is integrable.
Integrating the length of the interval between the two costs now gives
\[
 \E|H^{r+1}-H^r|=\E|A'-A|=2\int_{\mathbb R}q_r(t)\,dt\longrightarrow0.
\]
\end{proof}

\section{A packing and a matching upper bound}\label{sec:packing}

We now work on the finite pairing in Theorem~\ref{thm:kernel}. Put
$S=\sum_e W_e$ and $Q=\sum_e W_e^2$. Since the number of edges is
$(3N+B)/2$, the law of large numbers gives $S/N\to3/2$ and $Q/N\to3$
in probability. We will use repeatedly that, simultaneously for every set
$I$ of edges,
\begin{equation}\label{eq:cs}
 \wt(I)\le\sqrt{|I|Q}.
\end{equation}

\subsection{Local averages}
For any fixed radius $R$, all but $\op(N)$ cubic vertices have a radius-$R$
neighborhood which is a tree of cubic vertices. Indeed, exploring from a
uniform cubic vertex takes $O_R(1)$ pairings until the first collision or
noncubic vertex. At each step at most $B+O_R(1)$ of $3N+B-O_R(1)$ partners
cause such a failure. This bounds the expected fraction of exceptional
roots, and Markov's inequality gives the claim.

For any fixed local calculation with finite second moment, its sum over
these good vertices, divided by $N$, converges in probability to its tree
expectation. Conditional on the unweighted graph, the mean at each good
vertex is the tree mean. Disjoint neighborhoods use independent weights
and initial values. Each good neighborhood overlaps only $O_R(1)$ other
good ones, since the paths joining the two roots through an intersection
consist of cubic vertices. Thus the variance of the normalized sum is
$O_R(1/N)$, with the constant allowed to depend on the calculation.

Fix $r$ and use the tree rule of Section~\ref{sec:agree} wherever the required
branch is a cubic tree, setting the message to zero elsewhere. A good
vertex of radius $r+3$ sees all required messages through round $r+1$.
Call the other vertices bad, including all noncubic vertices. Their total
degree is $\op(N)$. Each message has bounded second moment conditional on
the graph, since it is either zero or has the tree law.

\subsection{A packing of paths}
Delete an edge $e=uv$ when
\begin{equation}\label{eq:finite}
 \Delta_e=W_e+H^r_{u\to v}+H^r_{v\to u}<0.
\end{equation}
Keep loops. On a good neighborhood the two branch values are independent
copies of $H$, independent of $W_e$. Hence at \emph{every} fixed depth
the expected deleted weight per good vertex, counting half of each incident
edge, is exactly $c_*$ by \eqref{eq:cost}. Local averaging and
\eqref{eq:cs} at bad vertices give retained weight $(a+\op(1))N$.

At a good vertex $v$ its preferred decision on $uv$ tests
$W_e+H^r_{u\to v}+H^{r+1}_{v\to u}$ by \eqref{eq:choice}.
Conditional on these branch values and $H^r_{v\to u}$, the independent $W_e$
has density at most one. Thus the probability of disagreement with
\eqref{eq:finite} is at most
$\eta_r:=\E|H^{r+1}-H^r|$. By a union bound and local averaging, at most
$(3\eta_r+\op(1))N$ good vertices have odd retained degree.

Remove all retained edges incident to bad vertices or vertices of odd
retained degree. The remaining nontrivial components are paths and cycles.
Every remaining path endpoint lost an incident edge, so there are at most
two endpoints per removed edge. The number of removed edges is
at most $(9\eta_r+\op(1))N$, and their weight is bounded by \eqref{eq:cs}.
There are $\op(N)$ disjoint cycles, uniformly over the packing. Indeed,
for fixed $g$, each cycle shorter than $g$ uses a distinct vertex whose
radius-$g$ neighborhood fails the tree condition. The longer cycles
number at most $N/g$. Let $g$ grow after $N$. Opening each cycle by
discarding one edge therefore costs $\op(N)$ weight.

It follows that for every fixed $\delta>0$ there is, with high probability,
a family of vertex-disjoint paths of weight at least $(a-\delta)N$ whose
number is $\op(N)$. To make the quantifiers explicit, minimize the number
of paths among families meeting this weight threshold, setting the minimum
to infinity if necessary. For any $\xi>0$ we can take $r$ large enough,
by Lemma~\ref{lem:stability}, to achieve the threshold with at most $\xi N$
paths with high probability. This proves the assertion for the minimum.
The independent initial messages were used solely to prove existence.

\subsection{Why no path can do better}
We need a lower bound on the cost of \emph{every} deletion set complementary
to a path or cycle. Split the weight of $e=uv$ between its endpoints by
assigning to $v$ the charge
\[
  s_{v,e}=\frac{W_e+H^r_{u\to v}-H^r_{v\to u}}2.
\]
These charges may be negative, but the two shares sum to $W_e$. A loop
gets half its weight on each incidence.

At a good vertex write $y_i=W_i+H^r_{\mathrm{in},i}$ for the three incoming
costs and $m_i=M(y_j,y_k)$ for the next outgoing messages.
First consider the ideal charges
\[
 s_i^\circ=\frac{y_i-m_i}{2}=y_i-\frac{d_i}{2},
 \qquad d_i=y_i+m_i.
\]
The pattern $x^*=x(y)$ also minimizes $s^\circ\cdot x$ over $\mathcal A$.
Indeed, another pattern differs in two coordinates $i,j$. Its excess
in the original costs is at least $|d_i|$ and at least $|d_j|$, by the
definition of a forced decision. Subtracting half their sum still leaves
a nonnegative excess. This explains the factor $1/2$ in the split.

The expected ideal minimum is exactly $c_*$. In the term
\[
 \tfrac12(W_i+H^r_{\mathrm{in},i}-m_i)
       \ind_{\{W_i+H^r_{\mathrm{in},i}+m_i<0\}},
\]
the two messages are independent copies of $H$ and independent of $W_i$.
Their signed contributions cancel by symmetry, leaving precisely the
half-edge cost in \eqref{eq:cost}. Replacing $m_i$ by the actual outgoing
message in round $r$ changes the minimum by at most half the sum of the
three message differences in absolute value. Its expectation therefore
changes by at most $3\eta_r/2$.

For the complement of a path or cycle the deletion pattern belongs to
$\mathcal A$ at every good vertex except possibly two endpoints.
The sum of squared incidence charges is $O_{\mathrm p}(N)$ by the uniform
second moment bound. Thus the total absolute charge on the bad incidences
and any two good stars is $\op(N)$ by Cauchy--Schwarz. The same bound
covers the omitted local minima, since
$|\min_{x\in\mathcal A}s_v\cdot x|\le\sum_{e\ni v}|s_{v,e}|$. Local averaging
of the minima over all good vertices now bounds every deletion cost below by
\[
 (c_*-3\eta_r/2-\op(1))N .
\]
Subtract from $S$ and let $r$ grow after $N$. This proves the upper bound
in Theorem~\ref{thm:kernel}.

\section{Joining the paths into a cycle}\label{sec:join}

The remaining issue is to turn the packing into a single cycle. We first reduce the lower bound to
the purely cubic case. Expose all edges incident to noncubic vertices and
remove those vertices. The unexposed pairing is uniform, and the total
deficit $\sum_v(3-\deg v)$ on the surviving vertices is at most $B$.
Repeatedly remove a vertex of degree zero or one, exposing its partner
in the latter case. Each removal decreases the deficit by at least one.
Thus at most $B$ vertices are removed and at most $B$ now have degree two.

Follow chains through the degree-two vertices to pair the remaining
cubic half-edges, ignoring components made entirely of degree-two vertices.
This pairing is uniform by symmetry under all permutations of the cubic
half-edges. Its order is $N-O(B)$. Give each new edge the weight of one
edge of its chain, chosen without looking at weights. These are independent
exponentials. A cycle lifts to a simple cycle of at least its assigned
weight, since distinct chains have disjoint interiors. We may therefore
start again with a uniform cubic pairing on $N$ vertices.

\subsection{Reserving random chords}
Fix a small $\tau>0$. We will reserve $s=\lfloor\tau N\rfloor$ random
chords, first finding a packing on $N_0=N-2s$ vertices. The following
operation explains why this is possible.

Pick a vertex $u$ and a half-edge at $u$ using only the surviving labels.
Reveal the partner, at $v$. If $u=v$, stop with failure. Otherwise remove
$uv$ and suppress the two degree-two vertices $u,v$, joining the two
outside partners at each. Stop with failure if any two of the four
remaining half-edges at $u,v$ were paired to each other. At order at
least $N/2$ the probability of failure is $O(1/N)$ by uniform exposure.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,thick]
\foreach \x in {0,6.3}{
 \foreach \y in {0,1.1}{
  \draw[ink] (\x,\y)--++(3.25,0);
  \fill[ink] (\x,\y) circle(1.8pt);
  \fill[ink] (\x+3.25,\y) circle(1.8pt);
 }}
\draw[->,thin] (3.65,0.55)--node[above,font=\small]{insert}(5.9,0.55);
\draw[accent,very thick] (7.925,0)--(7.925,1.1);
\fill[accent] (7.925,0) circle(2.2pt) node[below]{$v$};
\fill[accent] (7.925,1.1) circle(2.2pt) node[above]{$u$};
\end{tikzpicture}
\caption{Inserting a chord. Subdivide two distinct edges at $u$ and $v$
and join the new vertices. Deleting $uv$ and suppressing $u$ and $v$
recovers the original edges.}
\label{fig:insert}
\end{figure}

Conditional on success and the identity of the partner half-edge, the
smaller pairing is uniform. Indeed, each smaller pairing has exactly
the same list of inverse choices. Choose two distinct edges in order,
subdivide them at $u$ and $v$, and restore $uv$ as in
Figure~\ref{fig:insert}. Each of the two edges
has two orientations assigning its ends to the labeled half-edges at the
new vertex. These choices are in bijection with the original pairings
giving that reduction.

Repeat $s$ times. Record only the labels of the distinguished pair of
half-edges at $u,v$ at each step, forgetting the four outside partners.
The total failure probability is $O(\tau)$. Conditional on any
successful record, we can generate the graph in reverse from a uniform
pairing on $N_0$ vertices. At each insertion the two distinct edges are
uniform conditional on everything generated so far. Give the base edges
independent exponential weights. On subdivision pass the old weight to
one half by a fixed rule independent of weights, and give the other half
and the joining chord fresh independent weights. Conditional on the
unweighted construction all final weights are independent exponentials.
Traversing the full subdivision of an edge collects at least its old weight.

\subsection{Joining long and short paths together}
Choose the paths from Section~\ref{sec:packing} in the base graph, before
the insertions. Their number is $k=\op(N)$ and their weight is at least
$(a-\tau)N_0$ with high probability. Orient each path arbitrarily. Give each
path \emph{mass} equal to its number of edges, and let $A$ be the total
mass. By \eqref{eq:cs}, $A$ is at least a positive constant times $N$
with high probability for all sufficiently small $\tau$. Also $A\le N$.

On a path of $\ell$ edges mark the first and last $\lfloor\tau\ell\rfloor$
edges. Make a directed graph on the paths, putting an arc $i\to j$
when a new chord joins a subdivision point in the last block of $i$
to one in the first block of $j$. Allow $i=j$, since one chord may close
a long path by itself. This use of a directed graph of paths is related to
Anastos~\cite[Lemma 4.1]{Anastos-lower}.

With high probability every two groups of paths, each of mass at least
$t=\tau N$, have an arc from the first to the second, even when they overlap.
In fact, their respective last and first blocks each contain at least
$\tau t-k\ge\tau^2N/2$ original edges with high probability. The two
collections of edges are disjoint. Subdivision can only increase the
number of edges descending from either collection. Since there are at most
$3N/2$ current edges, each insertion has conditional probability at least
$c\tau^4$ of making a required connection, for an absolute $c>0$.
Given the base graph and paths, the chance of any failed pair is at most
\[
  4^k(1-c\tau^4)^s.
\]
Since $k/N\to0$ in probability, with high probability $k\log 4\le c\tau^4s/2$.
On this event the bound is at most $\exp(-c\tau^4s/2)=o(1)$.

\subsection{A weighted depth-first search}

We use a weighted version of the depth-first search argument in
\cite[Lemma 2.5]{KLS}, attributed there to Ben-Eliezer, Krivelevich and
Sudakov~\cite{BKS}. Run directed depth-first search, keeping
finished vertices, unvisited vertices, and a stack forming a directed path.
There is never an arc from a finished to an unvisited vertex. Consider the
instant just before the first pop that brings the finished mass to at least
$t$. The finished mass is still below $t$, and the unvisited mass is below
$t$ as well, since the pop leaves it unchanged and the two sets afterwards
cannot both have mass at least $t$. The stack therefore has mass greater than
$A-2t>2t$ for small $\tau$.

Take the shortest prefix and shortest suffix of the stack of mass at least
$t$ each. The prefix ends no later than the suffix starts. Otherwise,
deleting the last vertex of the prefix and the first vertex of the suffix
would leave two sets of mass less than $t$ covering the stack. An arc from
the suffix to the prefix closes a directed cycle, losing less than $t$ at
each end. If the arc starts and ends at the same path, we use its closing chord alone.
The cycle has mass greater than $A-4t$.

\paragraph{Completing the proof of Theorem~\ref{thm:kernel}.}
Follow the chosen chords, including any later subdivisions of them. On
each visited path follow the segment from the entering point to the
leaving point. This gives a simple cycle because the base paths are disjoint,
the two blocks on each path are disjoint, and the interiors of the
subdivided chords are disjoint from one another and from the base paths.
The omitted paths and all the trimmed ends account for at most
$4t+2\tau A\le6\tau N$ original edges. By \eqref{eq:cs} the cycle weighs at least
\[
 (a-\tau)(N-2s)-O(\sqrt\tau)N
\]
with high probability conditional on successful reduction. All constants
here are absolute. For any fixed target loss $\delta N$ we may take
$\tau$ arbitrarily small so this loss is below $\delta N$. The limiting
upper bound on the failure probability is then $O(\tau)$, from the reduction.
Sending $\tau$ to zero proves the cycle lower bound. Removing one edge
costs at most $\sqrt Q=\op(N)$ and gives the path lower bound. Together
with the upper bound in Section~\ref{sec:packing}, this proves the theorem.

\section{From the kernel to the random graph}\label{sec:transfer}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $C_1$ be the largest component and let its $2$-core be the graph
left by repeatedly deleting vertices of degree at most one. We recall
the part of the Ding--Kim--Lubetzky--Peres description that we need
\cite[Theorem 2, Lemma 3.5 and Section 4]{DKLP}.
Any property holding with high probability in the following model of
the core holds with high probability for the $2$-core of $C_1$.

Put $q=1-\mu$, where $\mu<1$ is the positive solution of
$\mu e^{-\mu}=(1+\varepsilon)e^{-(1+\varepsilon)}$.
Taking logarithms gives $-\log(1-q)-q=\varepsilon-\log(1+\varepsilon)$,
so Taylor expansion gives $q\sim\varepsilon$. In the comparison model
the kernel $K$ has minimum degree three. Conditional on its degrees it is
a uniform pairing. Each edge is independently replaced by a chain of
length $X_e$ with $\Pp(X_e>j)=(1-q)^j$ for integers $j\ge0$.

Only the two size estimates from \cite[Lemma 3.5]{DKLP} are needed for the
degrees. They give
\[
 |V(K)|=(4/3+\op(1))\varepsilon^3 n,\qquad
 |E(K)|=(2+\op(1))\varepsilon^3 n.
\]
Indeed, $d\le4(d-3)$ for $d\ge4$. Thus the total degree at noncubic vertices
is $B\le4(2|E(K)|-3|V(K)|)=\op(\varepsilon^3 n)$, leaving
$N=(4/3+\op(1))\varepsilon^3 n$ cubic vertices.

For each edge take an independent $W_e\sim\Exp(1)$ and put
\[
 X_e=\left\lceil\frac{W_e}{-\log(1-q)}\right\rceil .
\]
This gives the required geometric law. Since $q\le-\log(1-q)\le q/(1-q)$,
\[
 \sum_e|qX_e-W_e|\le q\sum_e(1+W_e)=\op(N).
\]
This single estimate compares the weights of \emph{all} paths and cycles.
Theorem~\ref{thm:kernel} applies conditionally on the degrees, since it holds
along every deterministic sequence with $N\to\infty$ and $B/N\to0$.
A kernel cycle lifts to a cycle of whole chains. A simple path in the
core consists of whole chains except possibly for two end portions,
which together cost at most $2\max_e X_e=\op(N/q)$, by the same coupling
and $\max_e W_e\le\sqrt Q$. A path meeting no junction lies in one chain.
Thus the model core has a cycle of length at least $(a-\op(1))N/q$,
and every path in it has length at most $(a+\op(1))N/q$.
Since $N/q\sim(4/3)\varepsilon^2 n$ in probability, these bounds,
expressed with any fixed tolerance on the $\varepsilon^2n$ scale, transfer
to the actual core.

It remains to account for paths outside the core. By \cite[Theorem 1
and the second remark following Theorem 2]{DKLPdiam}, the largest diameter
of any component is with high probability
\[
 D=O(\varepsilon^{-1}\log(\varepsilon^3n))=o(\varepsilon^2 n).
\]
The trees attached to the giant's core can contribute only at the ends
of a simple path. Each such portion is a shortest path in its tree and
in the whole component, so the two together cost at most $2D$. A path
wholly in one attached tree already has length at most $D$.

\par\needspace{7\baselineskip}
For the other components it suffices to count cycles. With high probability $|C_1|\ge3\varepsilon n/2$, by the classical
giant size estimate $|C_1|\sim 2\varepsilon n$ \cite{Luczak-component}. Conditional
on its vertex set, the graph on the remaining $m$ vertices has the
original independent-edge law conditioned on no outside component
outranking $C_1$ in size, with ties won by the least vertex label.
This decreasing event can only lower the probability of a specified cycle,
since forcing its edges present can only make the conditioning event
less likely. Writing $p=(1+\varepsilon)/n$, we have $mp\le1-\varepsilon/2$
on the size event. The conditional expected sum of all cycle lengths
outside $C_1$ is therefore at most
\[
 \sum_{j\ge3} j\,\frac{m^j}{2j}p^j=O(1/\varepsilon)
 =o(\varepsilon^2 n).
\]
Every edge of a path that lies on no cycle is a bridge and must occur
on a shortest path between the same endpoints. Thus every outside path
has length at most $D$ plus the sum just bounded, which is negligible
in probability by Markov's inequality.

Finally, removing one edge from a cycle gives a path. The two bounds
therefore yield both limits with common constant
\[
 \frac43a=\frac43\left(\frac9{16}+\frac{3\pi}{8\sqrt3}\right)
 =\frac34+\frac{\pi}{2\sqrt3}.\qedhere
\]
\end{proof}

\end{document}